\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage{needspace}
\definecolor{ink}{HTML}{123F55}
\definecolor{sea}{HTML}{006664}
\usepackage[colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=ink]{hyperref}
\hypersetup{pdftitle={The asymptotic rank of the graph tensor of a five-clique and a triangle sharing a vertex},pdfauthor={Klim Rumiantsev},pdfsubject={Graph tensors, G7.753, graph6 FQinw}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\RR}{\mathbb R}
\newcommand{\rk}{\widetilde R}
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\file}[1]{\texttt{\small #1}}
\newcommand{\ub}{\bar u}
\newcommand{\dd}{\mathrm d}

\newcommand{\gcode}{\texttt{FQinw}}

\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{sea}\textbf{GRAPH TENSORS}\quad / \quad RESEARCH PREPRINT\hfill 21 December 2026}
\par\noindent{\color{ink}\rule{\linewidth}{1.1pt}}
\begin{flushleft}
{\LARGE\bfseries\color{ink}The asymptotic rank of the graph tensor\\[3pt]
of a five-clique and a triangle sharing a vertex\par}
\vspace{9pt}
{\large Klim Rumiantsev}\quad
\href{mailto:klim.i.rumyantsev@gmail.com}{\small\texttt{klim.i.rumyantsev@gmail.com}}\par

{\small \href{https://doi.org/10.5281/zenodo.25471905}{doi:10.5281/zenodo.25471905}}\par
\end{flushleft}
\begin{abstract}
Let \(G\) be the union of \(K_5\) and \(K_3\) along a single vertex. Over every field, the asymptotic rank of its graph tensor of edge dimension \(n\ge2\) is \(n^{169/20}\). The three-block lower bound for this graph was known. Tomar exhibited a product of two metric trees showing that comparison in \(\cat\) spaces together with all nonnegative mass tests cannot prove the matching upper bound. We use the price of a common binary label at four sites. For two of the sites we minimize a shifted maximum of squared distances over a growing ball about a third. A secant bound on the resulting convex defect controls a planar projection that also sees the fourth site. Exact certificates combine these estimates for twelve choices of the pair and center. The proof, including the tensor inputs, is formalized in Lean~4. The result is unconditional for G7.753. Combined with earlier work it yields a conditional conclusion for the full seven-vertex census.
\end{abstract}
\par
\noindent\textbf{Use of AI}\quad OpenAI Codex contributed to proof development, formalization, verification and writing. The contributions statement details the division of work.\normalsize

\section{The result}
Let \(G\) have vertex set \(\{0,\ldots,6\}\) and edge set
\[
 E=\binom{\{0,2,4,5,6\}}2\ \cup\ \binom{\{1,3,6\}}2 .
\]
Thus \(G=K_1\vee(K_4\sqcup K_2)\). Its graph6 code is \gcode. This description fixes the graph independently of the index G7.753 in Tomar's census~\cite{census}.

Place \(\sum_{a=1}^n e_a\otimes e_a\) on each edge and group the factors incident with each vertex. Write \(T_n(G)\) for the resulting seven-party tensor over a field \(k\). Write \(R_k\) for ordinary tensor rank and set
\[
 \rk_k(T)=\inf_{m\ge1} R_k(T^{\otimes m})^{1/m}
          =\lim_{m\to\infty}R_k(T^{\otimes m})^{1/m},
 \qquad \tau_k(G)=\log_2\rk_k(T_2(G)).
\]
Copies at the same party are grouped in tensor powers. The limit follows by submultiplicativity for the nonzero tensors considered here.

\begin{theorem}\label{main}
For every field \(k\), including finite fields, and every integer \(n\ge2\),
\[
 \boxed{\quad \tau_k(G)=\frac{169}{20},\qquad \rk_k(T_n(G))=n^{169/20}.\quad}
\]
\end{theorem}

\noindent The exact value concerns asymptotic rank. It gives no assertion of equality for ordinary rank at a fixed tensor power. The formal statements are \file{S753.solution} and \file{S753.rank\_limit} in the companion source~\cite{artifact}.

\subsection{The size and source of the gap}
Merging parties cannot increase rank. Projecting each internal wire to a fixed coordinate removes it. In vertex order \(0,\ldots,6\), the word \(0001112\) gives three blocks with \(5,3,3\) wires between them. The resulting tensor is a rectangular matrix multiplication tensor. The rectangular exponent theorem~\cite{rectangle,code} gives the lower bound
\begin{equation}\label{lower}
 L(G)\ \ge\ \frac{(5\cdot3+3\cdot3+3\cdot5)^2}{4\cdot5\cdot3\cdot3}
       =\frac{169}{20}.
\end{equation}
Here \(L\) is the best exponent obtained from at most three blocks~\cite{wang}. In the rectangular formula for sorted weights \(a\le b\le c\), the value is \(b+c\) if \(a(b+c)\le bc\), and \((ab+bc+ca)^2/(4abc)\) otherwise. The latter case applies here. The value \(L(G)=169/20\) is already in~\cite[Theorem 8.15]{tomar}. Our proof only needs the displayed grouping.

The maximum cut is \(6+2=8\), since optimal cuts of both cliques can agree at their common vertex. The standard semidefinite cut relaxation takes the value \(17/2\). Indeed, for unit vectors on a clique of order \(s\),
\[
 \sum_{i<j}(1-\langle z_i,z_j\rangle)/2
 =\bigl(s^2-\|\textstyle\sum_i z_i\|^2\bigr)/4.
\]
Use a regular pentagon and a regular triangle on the same unit circle with one common vector. Thus even the semidefinite bound of Zhou~\cite[Theorem 1.9]{zhou2} leaves a gap of \(1/20\).

The graph also lies outside the near-bipartite regime of Grenfell's main sufficient condition~\cite{grenfell}. In that notation \(W=13\) and \(b=13-8=5\), whereas the threshold already contains \(8192b\). No two vertices have the same open neighborhood, so identifying false twins does not reduce its order.

There is a stronger obstruction. For a table \(d\) put
\[
 C(d)=\max_{\lambda_i\ge0,\ \sum_i\lambda_i=1}
                4\sum_{i<j}\lambda_i\lambda_j d_{ij}.
\]
Tomar~\cite[Theorem 8.15]{tomar} constructs a table in an \(\ell_2\) product of two metric stars with
\[
 \frac{\sum_{ij\in E}d_{ij}}{C(d)}
   =\frac{70676542}{8356035}>\frac{169}{20}.
\]
The four private vertices of the five-clique are at radius \(360\) on distinct legs in one factor. The other three vertices are on separate legs of the second factor at radii \(325,325,627\), the last for vertex \(6\). The unused coordinate is the center. For example, the cross distances to the two private triangle vertices are all \(485\). Rescaling to \(C(d)=1\) preserves the failure. In particular this obstruction lies at \emph{zero} spread of the cross distances, precisely where the extra price constraint will be used.

\subsection{Relation to the seven-vertex census}
Tomar~\cite[Theorem 8.34 and Remark 8.35]{tomar} isolates three cases among the 853 connected simple graphs on seven vertices. Two have exponent \(81/8\) by~\cite{earlier}. The present graph has a single common vertex and four private vertices on one side. The two-pole argument of~\cite{earlier} does not give the needed inequality. We retain the shifted minimax construction and use one common vertex, twelve genuine midpoint distances, and a joint system of bounds across the pairs.

\begin{corollary}\label{census}
Under hypotheses (H1), (H3), (H5), (H6) and (H13) in version 8 of~\cite{tomar}, \(\tau_k(F)=L(F)\) for every connected simple graph \(F\) on seven vertices over every field.
\end{corollary}
\begin{proof}
Use Theorem 8.34 of~\cite{tomar} for 850 graphs, the two equalities of~\cite{earlier} and Theorem~\ref{main} with~\eqref{lower} for the three exceptions.
\end{proof}
This is a deduction from the published census calculations. The Lean package proves Theorem~\ref{main} without these hypotheses. It does not formalize the full census.

\section{Reduction to a metric inequality}\label{reduction}
We detail the interface with the tensor theory, as the distinction between an arbitrary metric space and a spectral space is essential. We use the asymptotic spectrum~\cite{strassen}, the geometry of spectral prices~\cite{euclid,code}, and the conventions of~\cite{tomar}. A spectral point is a normalized, additive and multiplicative monotone on tensors under restriction. Its value on the binary wire between \(i,j\), in base-two logarithms, gives a pseudodistance \(d_{ij}\). Multiplicativity converts the price of the graph tensor into a sum. Duality gives a spectral point for which
\begin{equation}\label{dual}
 \tau_k(G)=\sum_{ij\in E}d_{ij}.
\end{equation}
The same theory gives \(\rk_k(T_n(G))=n^{\tau_k(G)}\) for \(n\ge2\). These steps are used in \file{S753.Space} and \file{S753.Bounds}.

\paragraph{Geometric input.}
The price of a common binary label at a finite list of sites is the base-two logarithmic price of the unit tensor with two summands placed at those sites. At two sites this is their distance. We use the following consequences of the spectral-space results, implemented in \file{Inputs}, \file{G7.Hull}, \file{G7.Realize} and \file{G7.Tangent}.
\begin{enumerate}
\item After identifying zero distances, the sites embed in a complete \(\cat\) spectral space. There is a closed geodesically convex set containing the sites such that every nonempty finite subset has common-label price at most one. Indeed the full original list has price one by normalization. Taking the closed convex hull and passing to sublists preserves this upper bound. In particular its diameter is at most one.
\item A logarithm at a point in the ambient space preserves radial lengths and contracts mutual distances. The resulting cone configuration can be realized in another spectral space with no increase of the price of the listed sites. Flat patches allow the Euclidean comparisons used below. These operations are applied to the list carrying the label. An auxiliary base point need not carry that label.
\item The distances from the spectral point form a table on seven sites satisfying
\begin{equation}\label{mass}
 4\sum_{i<j}m_i m_j d_{ij}\le\Big(\sum_i m_i\Big)^2
 \qquad(m_i\ge0).
\end{equation}
For integer masses repeat the sites \(m_i\) times and apply the complete graph bound \(N^2/4\) for \(N=\sum_i m_i\). Homogeneity and continuity suffice for real masses. The complete graph input over arbitrary fields is obtained from~\cite{khor} in \file{Inputs.Mass}. See also the conic bounds of Zhou~\cite{zhou1}.
\end{enumerate}

\paragraph{Ordering.}
Use the block order \((0,2,4,5,1,3,6)\), writing the sites as \(A_0,\ldots,A_3,B_0,B_1,H\). Put \(u_i=d(A_i,H)\), \(v_j=d(B_j,H)\), \(w_{ij}=d(A_i,B_j)\). The quantity to bound is
\begin{equation}\label{total}
 S=\underbrace{\sum_{i<k}d(A_i,A_k)+\sum_i u_i}_{S_5}
   +\underbrace{d(B_0,B_1)+v_0+v_1}_{S_3}.
\end{equation}
Suppose \(S>169/20\). Choose, among all maps of the seven positions into the current seven sites, one maximizing \(S\). Repetitions are permitted. Price and mass bounds persist, the latter by adding masses on equal images. Thus every further reassignment has nonpositive gain. Uniform masses on the two cliques give \(S_5\le25/4\) and \(S_3\le9/4\), so \(S_5>31/5\) and \(S_3>11/5\).

Let
\[
 d_*=\max_{j=0,1}\big(\max_i w_{ij}-\min_i w_{ij}\big).
\]
Exchange columns if necessary and permute the first four positions so that \(w_{00}\le w_{10}\le w_{20}\le w_{30}\) and \(d_*=w_{30}-w_{00}\). The second column need not be sorted. These choices cost nothing in~\eqref{total}.

\begin{lemma}[Exclusion]\label{exclusion}
A maximizing assignment as above with \(S>169/20\) is impossible.
\end{lemma}
We give the proof in Sections~\ref{outer}--\ref{finish}. It is computer-assisted. We describe the analytic estimates, how the finite witnesses use them and the exact checks on the witnesses. The large lists of coefficients and the proofs of the individual inequalities are part of the proof object~\cite{artifact}.

\begin{proof}[Proof of Theorem~\ref{main} from Lemma~\ref{exclusion}]
Starting with~\eqref{dual}, a strict excess would survive the finite maximization, contradicting the lemma. The reverse inequality is~\eqref{lower}. The edge dimension formula and the limit in Section~1 give the stated rank and its limit interpretation.
\end{proof}

\section{Elimination at large spread}\label{outer}
We use standard metric comparisons as in~\cite{bh}. The first certificate proves \(d_*<3/25\) under the strict excess hypothesis. It uses only the original 21 distances and a constant coordinate. We describe the inequalities behind \file{S753.Outer.Source}.

Write \(M_{ij}=1-2d_{ij}\), including \(M_{ii}=1\). This matrix is copositive by~\eqref{mass}. If \(x\) is a probability vector, \(g=Mx\) and \(b_i=x_i g_i\), then \(x-b\ge0\), since \(|M_{ij}|\le1\). Thus
\[
 0\le(x-b)^TM(x-b)
 \le x^TMx-2\sum_i x_i g_i^2+\Big(\sum_i x_i|g_i|\Big)^2
 \le x^TMx-\sum_i x_i g_i^2 .
\]
This quadratic test uses the same mass twice. Further tests come from the triangle and Ptolemy inequalities and the squared-distance comparison for points on two segments. Explicitly, let \(p_i,q_j\) be probability weights on the two ends of each segment, with lengths \(a,b\), respectively. Applying the \(\cat\) inequality twice bounds the squared distance between the division points above by
\[
 \sum_{i,j=0}^1 p_iq_j d_{ij}^{\,2}-p_0p_1a^2-q_0q_1b^2 ,
\]
where \(d_{ij}\) here denotes a cross distance. The expression is therefore nonnegative. We also use products of nonnegative affine forms and squares.

\paragraph{Two neighborhoods.}
For each of the following words in the original vertex order, put distance zero within a class and \(65/100\) between classes except on the indicated class pair, where the distance is \(91/100\).
\[
\begin{array}{c|c|c}
\text{word}&\text{long pair}&\text{internal edges}\\\hline
0001112&0,1&02,\ 45\\
0001122&0,2&02,\ 56
\end{array}
\]
The two tables correspond to the same three-block lower bound, but the common vertex has different roles. For either table \(z\), being within \(16/100\) in each of the 21 entries contradicts strict excess. The local polynomial identities are supplied in \file{Local201}, \file{Local202} and justified in \file{Near201}, \file{Near202} under \file{S753.Outer}. Consequently each of the two constraints
\[
 \sum_{i<j}(d_{ij}-z_{ij})^2-(16/100)^2\ge0
\]
is available on every surviving branch. This use of strict excess is important at the equality configurations.

\paragraph{Covering argument.}
Assume \(d_*\ge3/25\). At each inner node the sign of \(1000d_i-m\), for a specified coordinate \(i\) and integer \(m\), gives two closed alternatives. For example, the root uses \(i=4,m=223\) in the formal indexing. There are 52 leaves. Each combines the available nonnegative polynomials with nonnegative multipliers. After clearing denominators the resulting constant term plus the sum of all positive nonconstant coefficients is strictly negative. This is impossible because every nonconstant monomial has value in \([0,1]\). The branch proofs \file{Proof00} through \file{Proof51} are assembled by \file{Outer.Tree} and applied in \file{Outer.Narrow}. This proves the claimed strict bound on \(d_*\).

\section{A shifted minimum on growing balls}\label{ball}
Fix two distinct positions in the first block and one in the second. Denote the sites by \(A_+,A_-,B\), keeping the common vertex \(H\). Write \(O\) for the midpoint of the pair and set
\[
 2x=d(A_+,A_-),\quad y=d(B,O),\quad
 d(B,A_\pm)=m\pm\delta,\quad u_\pm=d(A_\pm,H),\quad v=d(B,H).
\]
Choose the signs so that \(\delta\ge0\). We apply the following construction only when \(y>0\) and \(m\delta<xy\). These strict inequalities are tested locally before every application. Set
\[
 \alpha=m\delta/y,\qquad t=y-r,\qquad \sigma=\alpha t,\qquad 0\le r\le y .
\]
Define
\begin{align}
 F(r)&=\min_{d(P,B)\le r}\max_{\pm}\{d(P,A_\pm)^2\mp2\sigma\},\label{minimum}\\
 D(r)&=F(r)-x^2-(y-r)^2.\label{defect}
\end{align}
The shift makes both terms at \(B\) equal at time zero and disappears when the ball reaches the midpoint. The variable \(D\) measures the excess above the midpoint comparison.

\begin{lemma}\label{convex}
The minimum exists, and a minimizer is at distance \(r\) from \(B\). The function \(D\) is convex, nonnegative and nonincreasing, with \(D(0)=m^2+\delta^2-x^2-y^2\) and \(D(y)=0\).
\end{lemma}
\begin{proof}
For fixed shift the maximum inherits the strong convexity inequality for squared distances. A minimizing sequence in the closed convex ball is Cauchy by the midpoint inequality and converges by completeness. Averaging the two terms in~\eqref{minimum} gives a lower bound \(x^2+d(P,O)^2\ge x^2+t^2\). The endpoint assertions follow by using \(B\) and \(O\).

Without the ball constraint the minimum lies on the segment of the pair, by metric projection. On that segment it lies at distance \(\min(x,\sigma/x)\) from \(O\) toward \(A_-\), by balancing the two expressions or taking the endpoint. For \(r<y\) this distance is less than \(t\), so the unconstrained minimum is outside the ball. Any interior minimum would be global by convexity along geodesics. At \(r=y\) use \(O\), and at zero use \(B\).

Interpolate minimizers at radii \(r_1,r_2\) along a geodesic. The interpolant is feasible at the interpolated radius, the shift is affine and the squared-distance convexity correction at fraction \(\lambda\) is at least \(\lambda(1-\lambda)(r_2-r_1)^2\) since the two minimizers are on their spheres. Subtracting \(x^2+(y-r)^2\) leaves convexity of \(D\). Nonnegativity and the value at \(y\) imply monotonicity.
\end{proof}

For \(0\le l<r<y\) put
\[
 \eta=\frac{D(l)-D(r)}{2(r-l)},\quad g=t+\eta,\quad f=F(r).
\]
Convexity gives \(\eta\ge0\), \(D(r)\le D(0)-2r\eta\), and
\begin{equation}\label{ramp}
 F(r+h)\ge f-2gh+h^2\qquad (0<h\le t).
\end{equation}
Hence no point within radius \(r+h\) can satisfy both squared-distance budgets \(f\pm2\sigma-2(g\pm\alpha)h\). This is the contact obstruction. It uses a left secant, so neither differentiability of \(F\) nor a smooth choice of minimizers is needed.

\section{Four sites and two anchors}\label{tilt}
We explain how the price constraint supplies information missing from the metric relaxation. Throughout this section put
\[
 q=684/1000,\quad Q=15/17,\quad A=729/1000+8/17,\quad d_0=Q-q.
\]
Let \(P\) minimize~\eqref{minimum}. A logarithm at \(P\) gives two initial vectors for \(A_\pm\). They lie in a Euclidean sector, possibly degenerate. Denote half their distance by \(T\). The original half-distance is \(x\), and \(T\le x\).

\subsection{The active chord}
Suppose for some \(j>\alpha^2\) that
\begin{equation}\label{speed}
 f-g^2-\alpha^2>2|\sigma-g\alpha|,\qquad
 (j-\alpha^2)(f-g^2-j)\ge(\sigma-g\alpha)^2.
\end{equation}
Then both constraints are active, \(T^2\ge j\), and
\begin{equation}\label{det}
 (T^2-\alpha^2)(f-g^2-T^2)\le(\sigma-g\alpha)^2 .
\end{equation}
Here is the direction argument behind \file{Stuck.contact} and \file{Stuck.det\_bound}. A single active vector has norm exceeding its required speed \(g\pm\alpha\), and a short movement towards it beats the budget while the other inequality has slack. With two active vectors, a convex combination with weights \((1\pm z)/2\) has squared norm minus squared required speed
\[
 f-g^2-T^2+2z(\sigma-g\alpha)+z^2(T^2-\alpha^2).
\]
If \(T^2<j\), substitution of \(j\) for \(T^2\) lowers this expression strictly for \(|z|<1\). The substituted quadratic is nonnegative by~\eqref{speed}, and the original expression is strictly positive at the endpoints. Hence a common direction of norm less than one beats both linear budgets. Indeed the minimum over the weights of the norm of the combination minus its required speed is positive. The elementary minimax theorem on the unit disk in the sector gives the same value after maximizing the smaller directional surplus, since each combination lies in the sector. First variation and the triangle inequality for \(B\) now contradict~\eqref{ramp}. The formal proof implements this step by the contact lemmas of \file{G7.Barrier}. If~\eqref{det} failed, a slightly larger value than \(T^2\) could serve as \(j\), again impossible.

Assume further \(j>\sigma\). Set \(\theta=\alpha/T\), \(c=\theta^2\), \(h_0=\sigma/T^2\). The endpoints in the sector have coordinates
\[
 ((h_0\pm1)T,Y),\qquad Y\ge0,\qquad f=(1+h_0^2)T^2+Y^2 .
\]
In particular \(h_0 T=\theta t\). Equation~\eqref{det} implies
\begin{equation}\label{chord}
 T^2\ge x^2-2t\eta-\eta^2/(1-c),\qquad
 (1-c)Y^2\le(g-ct)^2 .
\end{equation}
For the second inequality substitute \(f=T^2+ct^2+Y^2\) and \(\sigma-g\alpha=-\alpha\eta\) in~\eqref{det}.

\subsection{A support inequality with a direction constraint}
Let \(U_2^2=(u_+^2+u_-^2)/2\), \(\ub=(u_++u_-)/2\) and define
\[
 L_0=f+(v-r)^2-U_2^2,\qquad
 L'=L_0-2ct^2-\tfrac12 h_0|u_+^2-u_-^2|.
\]
For \(L'>0\), we have \(Y>0\). Under the additional condition
\(\alpha Y^2\le (T^2+\alpha t)(g-ct)\), there are \(w,a\) with
\begin{align}
 w^2+a^2&\le1,\qquad Y\le (g-ct)w+Y\theta a,\label{dir}\\
 QL'&\le 2Y\{1-AT+d_0Y-qrw\}.\label{support}
\end{align}
The same \(w\) occurs twice. Allowing an independent choice in each inequality loses the needed bound.

We give details of the projection argument. In the first tangent space let \(o\) be the origin. Give the endpoints weights \((1\mp h_0)/2\), whose barycenter on the chord is \((0,Y)\). Subtracting the variance \((1-h_0^2)T^2\) from the weighted upper bound on the squared distances to \(H\) and using \(d(o,H)\ge|v-r|\) gives the lower bound \(L'\) on twice the vertical scalar product in a Euclidean realization preserving the radial length of \(H\). If \(Y=0\) the same comparison in the sector by the \(\cat\) inequality gives \(L'\le0\).

For positive \(Y\) put \(N=Y^2/(g-ct)\), \(b=N\alpha/T^2\). The extra condition is exactly \(b\le1+h_0\), so the chord contains the point of horizontal coordinate \(bT\). For \(0<s<1\) use the test point \(W_s=s((1-s)bT,Y)\). Pairing it with the two endpoint vectors gives strictly more than \(s(1-s)N(g\pm\alpha)\) in both cases. If its pairing with the vector for \(B\) were greater than \(-s(1-s)Nr\), first variation would permit simultaneous strict advance. Thus
\begin{equation}\label{probe}
 \langle W_s,B\rangle_o\le-s(1-s)Nr ,
\end{equation}
where the pairing is the polarization of squared distances at \(o\). This comparison is implemented by \file{Trial.push}.

One must retain both~\eqref{probe} and the radial estimate for \(H\) when passing to Euclidean space. The following construction avoids assuming that projection onto a sector preserves prices. On a flat convex patch and for one extra site, choose an interior point within \(\epsilon/2\) of a prescribed anchor at which the restricted squared distance to the extra site is differentiable. The flat-patch theorem and a logarithm there extend the flat realization to the extra site. Distances on the old patch are unchanged, other distances contract, and distances from the anchor decrease by at most \(\epsilon\) by the triangle inequality. The price bound persists. This is \file{lift\_one}.

Apply it first to \(B\) with anchor \(W_s\), then to \(H\) with anchor \(o\). The second lift preserves the enlarged patch. The losses in \(d(W_s,B)\) and \(d(o,H)\) are at most \(\epsilon\) and \(2d(o,W_s)+2\epsilon\), respectively. This is \file{two\_anchors}. Take \(\epsilon=s^2\). In Euclidean coordinates write the two components of \(B\) as \(-r(a,w)\) relative to \(o\). Their normalized squared sum is at most one by contraction. In~\eqref{probe} the polarization error in the upper bound is \(O(s^2)\), since the radial length of \(B\) can only decrease. Divide by \(s\) and pass to a limit in the closed unit disk. This gives \(Nr\le r(Yw+bTa)\), equivalently~\eqref{dir}. The loss for \(H\) tends to zero without division.

For completeness, the Euclidean price used at this step is the normalized width
\(\sqrt{2\pi}\,\mathbb E\max_i\langle Z,z_i\rangle\) for a standard Gaussian \(Z\). In a plane it is the semiperimeter of the hull. Projection followed by averaging with the horizontal reflection \(x\mapsto -x\) and interchanging the endpoints reduces the width by convexity and symmetry. The resulting points are \((\pm T,Y),(0,B_y),(0,H_y)\). The support inequality is
\[
 1\ge AT+q(Y-B_y)+Q(H_y-Y).
\]
For \(B_y<Y<H_y\) it follows by supporting the two Euclidean lengths in the semiperimeter with the disk vectors \((729/1000,q)\), \((8/17,Q)\). Equivalently use the unit vector with first coordinate \(\sqrt{1-q^2}\) in the first support and then reduce that coefficient. Convexity extends the supporting plane to all heights. Using \(B_y=-rw\) and \(2YH_y\ge L'\) in the limit proves~\eqref{support}. See \file{Disk}, \file{Project} and \file{Section} for the closed-limit argument.

\subsection{Why the product of stars is excluded}\label{stars}
Consider the exact distance table from Theorem 8.15 of~\cite{tomar}, divided by its mass normalization \(C=8356035/7237\). The following argument applies to \emph{any} putative realization of that table in our spectral region. We do not assume its midpoints are inherited from the product of stars.

Choose any two of the four private clique vertices. Then \(x=360/C\) and each \(B_j\) is at distance \(485/C\) from both ends. The distance from \(B_j\) to their midpoint is at most \(325/C\), because \(485^2-360^2=325^2\). The two bounds must both be equalities since \(d(B_0,B_1)=650/C\). Taking either \(B_j\) gives
\[
 y=325/C,\quad u_\pm=723/C,\quad v=952/C,\quad
 x^2+(v-y)^2=U_2^2 .
\]
Thus \(\delta=0\) and \(D(0)=0\), so \(D\) vanishes everywhere. At \(r=y/2\) take the secant from zero. We have \(g=t>0\), \(\alpha=\sigma=0\) and \(f=x^2+t^2\). The tests~\eqref{speed} hold with \(j=x^2\). Hence \(T=x\), \(Y=t\), \(L'=2t(v-r)>0\) and~\eqref{dir} forces \(w=1\). Inequality~\eqref{support} now reduces to
\[
 1\ge Ax+qy+Q(v-y)
 =\frac{360A+325q+627Q}{C}
 =\frac{2475727041}{2367543250}>1.
\]
This calculation isolates the extra information supplied by the common label. The full proof must also control nonzero defects and asymmetric endpoint data.

\section{Quantitative bounds for a secant}\label{rate}
This section states the numerical rule used by the certificates. All its constants are local to an interval \([L,R]\). Define
\[
 J=Ax-d_0 y+Qv-1,\qquad
 \mathcal B_0=Q(x^2+(v-y)^2-U_2^2),\qquad
 C_\times=2\delta\,\ub\,|u_+-u_-| .
\]
 The term \(\mathcal B_0\) is nonpositive by midpoint comparison at \(H\) and \(|v-y|\le d(H,O)\).

Take bounds \(0<x_l\le x\le x_h\), \(0\le L<R\le y_l\le y\le y_h\le v\le V\), \(m\le M\), \(2\delta\le d\). Choose \(e>0,j>0\) and \(0\le s\le\sqrt j\). Put
\[
 G_0=y_h-L,\quad g_*=G_0+e,\quad a_0=Md/(2y_l),\quad
 \epsilon=a_0^2/j,\quad C_*=1-Ax_h-qR,\quad \lambda=qR/C_*.
\]
The checks in \file{Band.Good} are, besides the interval and sign conditions,
\begin{align*}
 j-a_0^2&>a_0g_*, &
 x_l^2-2G_0e-e^2-a_0^2&>2a_0e,\\
 (j-a_0^2)(x_l^2-2G_0e-e^2-j)&\ge a_0^2e^2,&
 1-Ax_h-qy_h&>0,\quad 2(\lambda+\epsilon)<1.
\end{align*}
Define the following constants, all evaluated by rational operations.
\begin{align*}
 b&=[2(1-\lambda-\epsilon)]^{-1},&
 m_*&=(2G_0+e/(1-\epsilon))/(x_l+s),\\
 C_0&=C_*(1-b)-(q+d_0\epsilon/(1-\epsilon))G_0,&
 f_1&=QM(1-L/y_h)/(2j),\\
 f_2&=(-C_0)_+ M^2(1-L/y_h)/(2jy_l),&
 z_+&=\max(0,z).
\end{align*}
Choose \(K>0\) satisfying
\begin{align}
 K/2\ \ge\ &1-Ax_l+d_0(2G_0+e)-qL+Ag_*m_*\notag\\
 &+\epsilon\{(1-As-qL)b+d_0(2\epsilon G_0+e)/(1-\epsilon)\}.\label{smallK}
\end{align}
For the large secants also require
\begin{equation}\label{largeK}
 Q(m^2+\delta^2-x^2-y^2-2Le)+2(y-r)J\le Ke
 \quad(L\le r\le R).
\end{equation}
One check for~\eqref{largeK} replaces \(2(y-r)J\) by \(\max(0,2G_0J)\), uses \(y_l,V,M,d\) in the appropriate directions and maximizes the concave quadratic in \(x\) at \(AG_0/Q\) clipped to \([x_l,x_h]\), or at \(x_l\) for the zero branch. Alternatively, if \(m-0.729x-qy\le W\) and \(J\le U\) were proved earlier, it suffices to check
\[
 Q(2MW_++d^2/4-2Le)+2G_0 U_+\le Ke .
\]
Indeed \(0.729^2+q^2\le1\) and \(m^2-x^2-y^2\le 2M W_+\).

\begin{lemma}[Secant inequality, \file{S753.rate}]\label{ratelemma}
For \(0\le l<r<y\), \(r\in[L,R]\), the preceding tests imply
\begin{equation}\label{rateineq}
 \mathcal B_0+QD(r)+2(y-r)J\le K\eta+f_1 C_\times+f_2(2\delta)^2 .
\end{equation}
\end{lemma}
\begin{proof}
If \(\eta\ge e\), use \(\mathcal B_0\le0\), \(D(r)\le D(0)-2Le\) and~\eqref{largeK}. Otherwise \(\alpha\le a_0\), \(t\le G_0\) and \(g\le g_*\). Since \(f\ge x^2+t^2\), the tests imply~\eqref{speed} and \(j>\sigma\). They also imply the extra direction condition in Section~\ref{tilt} by~\eqref{chord} and \(T^2-\alpha^2\ge j-a_0^2>a_0g_*\). We have \(c\le\epsilon\) and
\[
 T\ge T_0=\sqrt{x^2-2t\eta-\eta^2/(1-\epsilon)}
 \ge\sqrt j,\qquad x-T_0\le m_*\eta .
\]
For the middle bound use the determinant test for \(j\) and \(\epsilon=a_0^2/j\).

The term \(Qh_0|u_+^2-u_-^2|/2\) is at most \(f_1 C_\times\). If \(L'\le0\), subtracting this loss from the left of~\eqref{rateineq} leaves at most
\(-2t(1-Ax-qy+Q(1-c)t)\le0\). Otherwise apply~\eqref{dir}--\eqref{support}. Set \(C=1-AT_0-qr\ge C_*\) and \(Z=Y/g\). Then
\begin{align*}
 Z[1+\lambda(1-w)]&\le(1-ct/g)(1+bc)\le1+c(b-t/g),\\
 Z^2&\le1+c\{1/(1-\epsilon)-2t/g\}.
\end{align*}
For the first inequality, \(0<w\le1\) by~\eqref{dir}. Use \(w[1+\lambda(1-w)]\le\lambda+(1-\lambda)w\). With \(R_0=1+bc\), the disk bound gives
\[
 \lambda+(1-\lambda)w+R_0\theta a
 \le\lambda+\sqrt{(1-\lambda)^2+cR_0^2}\le R_0 ,
\]
where the last step follows by squaring and \(2b(1-\lambda-c)\ge1\). The second inequality follows from~\eqref{chord}.

As \(qr\le\lambda C\), substitution into~\eqref{support} gives
\begin{align*}
 QL_0-f_1C_\times
 &\le 2g(C+d_0g)\\
 &\quad+2c\{C(bg-t)+d_0(g^2/(1-\epsilon)-2gt)+Qt^2\}.
\end{align*}
In braces the terms independent of \(\eta\) after substituting \(g=t+\eta\) are at most \(-t C_0\), using \(C\ge C_*\) and \(b\le1\). The others are bounded by
\(\eta\{(1-As-qL)b+d_0(2\epsilon G_0+e)/(1-\epsilon)\}\).
The possible loss \(2ct(-C_0)_+\) is bounded by \(f_2(2\delta)^2\). Finally
\[
 L_0=x^2+(v-y)^2-U_2^2+D(r)+2t(v-r).
\]
Using \(x-T_0\le m_*\eta\) in the first line and~\eqref{smallK} gives~\eqref{rateineq}.
\end{proof}

\section{Combining intervals without differentiating}\label{sum}
Set \(\mathcal M=\mathcal B_0+2yJ\). For a certified interval let \(\rho=2(R-L)/K\). The rule used by \file{Leg.Fits.segment} is
\begin{equation}\label{leg}
 D(L)\ge(1+Q\rho)D(R)+
 \rho\{\mathcal M-(L+R)J-f_1 C_\times-f_2(2\delta)^2\}.
\end{equation}
Indeed, divide \([L,R]\) into equal pieces. Multiply~\eqref{rateineq} on each piece by twice its length and sum, replacing \(D(r)\) on the left by \(D(R)\). The secant terms telescope and the right-endpoint sums of an affine function converge to its midpoint value times the length. If \(R=y\), approach \(R\) from below using \(D(r)\ge D(R)\). Repeated bisection suffices. Increasing either loss coefficient preserves the inequality, so different subintervals of the admissible range of \(y\) can share one bound.

Apply~\eqref{leg} to disjoint consecutive intervals, allowing gaps by monotonicity. Starting at \(h\) with weight \(c_0=1\), add \(c_0\rho\) times \((1,(L+R)/2,f_1,f_2)\) to a running vector \((\omega,\mu,F_1,F_2)\) initially zero and replace \(c_0\) by \(c_0(1+Q\rho)\). Discard the final nonnegative defect. Thus
\begin{equation}\label{tally}
 D(h)\ge \omega\mathcal M-2\mu J-F_1 C_\times-F_2(2\delta)^2=:\mathcal B .
\end{equation}
This explains why a separate optimization for each pair can still contribute to a common linear system. The inputs \(u_\pm,v,m,x,y\) are never replaced by independently chosen optimizers.

\subsection{An initial interval with a different estimate}
Most applications take \(h=0\). In 116 applications the first six subintervals cover \([0,h]\) and use a distinct estimate. We record its role explicitly. Let \(\tau_0=m\delta\), \(W_r=\sqrt{F(r)}\). The local conclusion of \file{PathData.early}, subject to the parameter tests of \file{EarlyPiece.Fits}, is
\begin{equation}\label{early}
 2W_r-1+(v-r)^2
 \le 2(v-r)(y-r+\eta)+\{P+2(v-r)E\}\tau_0^2.
\end{equation}
Here \(P,E\) are nonnegative bounds specific to the subinterval. This step uses the price of a label shared by the two ends, \(H\) and a center in the closed convex region. Its proof uses the same contact test, now with the semiperimeter constraint for the shortened radial vector to \(H\). The certificate is conditional on the explicit local tests, not on~\eqref{early} as an external hypothesis. Appendix~\ref{earlyapp} gives more detail.

Write \(p(r)=1+18r/5\), \(\Phi(r)=(v-r)p(r)\). On a cell \([a,b]\), choose \(P+2vE\le Vk\), an upper bound \(U\) on \(W_r\) with \(18v/5\le1+1/U\), a unit pair \((p_1,p_2)\) and a scalar \(z\). Set
\[
 I_i=\int_a^b r^i p(r)\,\dd r,\qquad
 E_{ab}=I_0\{2(p_1x+p_2y)-1+2z(v-y)-z^2\}
       +2(y-p_2)I_1-I_2 .
\]
Then \file{Cell.Fits.integral} gives
\begin{equation}\label{cell}
 E_{ab}-I_0 y^2-VkI_0\tau_0^2\le \Phi(a)D(a)-\Phi(b)D(b).
\end{equation}
To see this, use \(2W_r\ge2(p_1x+p_2t)+D(r)/U\), by completing a square. Use \(2z(v-y)-z^2\le(v-y)^2\). In~\eqref{early} the difference \((v-r)^2-2(v-r)t\) is \((v-y)^2-t^2\). The term \(p(r)D(r)/U\) covers the increase in \(\Phi\), since \(\Phi'\le18v/5-1\le1/U\). Applying the secant estimate on subdivisions and summing gives~\eqref{cell}. Only polynomial moments are required.

Let \(J_h=\int_0^h p(r)\,\dd r\), \(K_h=\sum kI_0\), \(E_h=\sum E_{ab}\), and take \(h\le v_l\le v\le V\). Choose \(c_1\ge0\) with \(1+K_hm^2\le8c_1m\). Summing~\eqref{cell} and using~\eqref{tally} yields
\begin{equation}\label{hybrid}
 (v_l-h)p(h)\mathcal B+E_h-J_h y^2
 \le V\{(m+c_1(2\delta)^2)^2-x^2-y^2\}.
\end{equation}
A nonpositive constant may be added on the left. The estimate uses \(D(h)\ge0\) when reducing its coefficient. The direct case is the same algebra with coefficient one on \(\mathcal B\), no \(E_h,J_h\), right multiplier one, and \(c_1=1/(8m_l)\) for \(0<m_l\le m\).

\section{The common system and exact elimination}\label{finish}
\subsection{Linearization}
Write \(R_*\) for the multiplier of \(\mathcal B\) and \(V_*\) for the right multiplier in~\eqref{hybrid} or its direct version. Let \(w=m+c_1(2\delta)^2\) and \(W=M+c_1d^2\). The choice of \(c_1\) ensures \(W\ge w\ge\sqrt{x^2+y^2}\). For a unit pair \((p,z)\),
\[
 w^2-x^2-y^2
 \le 2W(w-px-zy)-(zx-py)^2 .
\]
This follows by factoring \(w^2-(px+zy)^2\). Move the last square to the left. The coefficients of \(x^2,y^2,2xy\) there are
\[
 k=R_*Q\omega+V_*z^2,\quad
 l=R_*(2q-Q)\omega+V_*p^2-J_h,\quad
 b=R_* A\omega-V_*pz .
\]
The checks \(k>0\), \(kl\ge b^2\) permit a lower supporting plane at the specified \((x_0,y_0)\). Use a tangent also for \(v^2\). If \(\ub\in[u_l,u_h]\) use
\[
 U_2^2\le(u_l+u_h)\ub-u_lu_h+(u_+-u_-)^2/4,\qquad
 C_\times\le\frac{u_h}{2}\big((2\delta)^2/\xi+\xi(u_+-u_-)^2\big)
\]
for a chosen \(\xi>0\). The first formula retains a variance term even when the average has a narrow range. We obtain a linear inequality in \(x,y,m,v,\ub,(2\delta)^2,(u_+-u_-)^2\). The exact identity and direction of the inequality are in \file{Touch.row\_id} and \file{Touch.support}.

\subsection{Coordinates shared by all trajectories}
On a range \([a,D_*]\) of \(d_*\), the actual vector used by \file{Inner.World} has coordinate 0 equal to 1 and the following 51 coordinates. Pairs \(i<k\) are in lexicographic order.
\begin{center}
\begin{tabular}{@{}rl@{}}
\toprule
Indices & Values\\\midrule
1--6 & \(x_{ik}=d(A_i,A_k)/2\)\\
7 & \(d(B_0,B_1)\)\\
8--13 & \(u_i\), then \(v_j\)\\
14--21 & \(w_{ij}\), by row\\
22--33 & \(y_{ik,j}=d(B_j,\operatorname{mid}(A_i,A_k))\), by column\\
34--45 & \(\chi_{ik,j}=(w_{ij}-w_{kj})^2/D_*^2\), by pair\\
46--51 & \((u_i-u_k)^2\)\\\bottomrule
\end{tabular}
\end{center}
The coordinates are in \([0,1]\). The denominator is the positive upper endpoint, even when \(d_*=0\). Using the same \(y_{ik,j}\) in every bound is necessary. For example, \(y_{ik,0}+y_{ik,1}\ge d(B_0,B_1)\) uses one and the same midpoint. Also \(D_*\chi_{ik,0}\le w_{k0}-w_{i0}\) by sorting. For either column \(\sum_{i<k}\chi_{ik,j}\le4\), since a convex sum of squared differences on an interval of length \(D_*\) has a maximum at a corner, where at most four pairs differ.

In addition to the 5,296 mass rows and the trajectory bounds, we use triangle inequalities, affine consequences of the ordering, and tangents and secants of squares. A useful source of other rows is a common point \(O_s\) dividing \(A_+A_-\) with weight \((1+s)/2\) on \(A_+\). For \(|s|\le1\),
\[
 d(B,O_s)^2+(1-s^2)x^2\le m^2+2ms\delta+\delta^2 .
\]
Here \(\delta\) may have either sign if the endpoints were fixed before choosing the column. With \(m\ge m_l>0\), the square root on the right is at most \(m+s\delta+(2\delta)^2/(8m_l)\). Supporting the norm on the left gives linear bounds. Applying them to both \(B_j\) with the same \(O_s\) controls their distance.

For an example involving \(H\), choose \(s=(u_--u_+)/(u_-+u_+)\) when \(0<u_l\le u_\pm\le u_h\). Put \(t_s=\sqrt{1-s^2}\). The same comparison gives
\(d(H,O_s)\le t_s\sqrt{\ub^2-x^2}\).
For nonnegative unit pairs \((p,q'),(a',b')\) with \(a'>0\), the triangle inequality and Cauchy--Schwarz give
\begin{align*}
 (p+q'b'/a')x+q'v
 &\le m+(2\delta)^2/(8m_l)+|s\delta|+\ub K(t_s),\\
 K(t)&=\sqrt{(p(1-t)+q'b'/a')^2+t^2(q')^2}.
\end{align*}
Indeed apply the norm support at \(B\) with coefficients \(p,q'\) and absorb the remaining \(x\) and \(d(H,O_s)\) terms in \(K\). The interval \(2\sqrt{u_lu_h}/(u_l+u_h)\le t_s\le1\) permits a secant for \(K\). The resulting decrease from \(K(1)\) absorbs a multiple of \(s^2\) since \(1-t_s\ge s^2/2\). Completing the square against \(|s\delta|\) costs a multiple of \(\delta^2\).

\paragraph{One reproducible instance.}
In \file{Inner/ChargeS000.lean}, \file{row1188} applies the direct rule to pair index 1 and column 0. The previously proved bounds include
\[
 7273/25000\le x\le33047/100000,\qquad
 2427/10000\le y\le206/625 .
\]
In \file{Paths000.lean}, \file{path0} uses 15 intervals of length \(3/250\) ending at \(9/50\). The first has \(K=269229/100000\), \(f_1=1715737500/525663817\), \(f_2=0\). The four adjacent slices of \(y\) in \file{Bands0000.lean} have intermediate endpoints \(10577/40000,5723/20000,2463/8000\). The first slice takes \(e=1/25\), \(j=30921401/500000000\). The four tests validate the same output coefficients, so no choice of an unknown \(y\) is built into the row.

\subsection{Integer checks and completion}
Represent inequalities by rows \(l\) with \(l\cdot X\ge0\), where \(X\) is the common vector. After scaling by \(34\cdot10^{27}\), rounding input coefficients up preserves nonnegativity because every coordinate is nonnegative. For a required conclusion round down, so proving the rounded row implies the original one. These directions are checked by \file{Inner.Round.raise} and \file{Inner.Round.lower}.

For each required row \(g\) use the supplied integer multipliers \(h_i\ge0\), form \(z=\sum_i h_i l_i-10^{36}g\) and test
\begin{equation}\label{ledger}
 z_0+\sum_{j=1}^{51}\max(0,z_j)\le0 .
\end{equation}
This bounds \(z\cdot X\) above on the entire cube and proves \(g\cdot X\ge0\). The final row in each range has a strict test and is the negative of the input row for \(S\ge169/20\). Thus it contradicts that input. There is no tolerance for a positive residual.

\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Range of \(d_*\) & Input rows & Intermediate bounds & Trajectories & Intervals\\\midrule
\([0,1/25]\) & 2,380 & 812 & 193 & 2,534\\
\([1/25,1/10]\) & 3,724 & 1,894 & 641 & 8,984\\
\([1/10,3/25]\) & 3,264 & 1,360 & 341 & 3,681\\\midrule
Total & 9,368 & 4,066 & 1,175 & 15,199\\\bottomrule
\end{tabular}
\end{center}
Intervals in this table count uses of~\eqref{leg}, with repetitions. There are 807 stored paths, 4,339 distinct indexed interval tests and 17,356 rational slices. The 116 paths with initial estimates use another \(116\cdot6\) cells counted with multiplicity. The three strict final checks bring the number of weighted sums to 4,069. Every intermediate row may depend only on bounds already proved. The files named \file{Demand}, \file{Use} and \file{Closed} encode implications, their ordered applications and their proofs. Thus neither the search software nor a linear programming oracle is required to validate the results.

\begin{proof}[Completion of the proof of Lemma~\ref{exclusion}]
The outer tree leaves \(0\le d_*<3/25\). At least one of the three closed intervals in the table contains this value. The proofs \file{S753.Inner.LPS.closed}, \file{LPM.closed} and \file{LPF.closed} derive the respective contradictions by~\eqref{ledger}. Their union includes both shared endpoints. The composition is \file{S753.excluded}.
\end{proof}

\section{Two variable wires}\label{wires}
The argument also yields a family of tensors with different edge dimensions. This deduction is separate from the formal statement.

\begin{corollary}
Choose any two disjoint edges of the five-clique. Assign them arbitrary integer dimensions \(d_1,d_2\in[1,n]\), keeping every other edge at dimension \(n\ge2\). The asymptotic rank is \(n^{169/20}\) over every field.
\end{corollary}
\begin{proof}
If vertex 6 is unmatched, a permutation of the four private clique vertices takes the chosen matching to \(02,45\). If it is matched, the matching can be taken to \(02,56\). Respectively use the words \(0001112\) and \(0001122\). The two varying edges are internal, and the crossing multiplicities are a permutation of \(5,3,3\). Projection on the two internal wires and grouping give~\eqref{lower} in either case. In the reverse direction, restricting the two wires of \(T_n(G)\) to the indicated dimensions gives the tensor in question. Apply Theorem~\ref{main}.
\end{proof}
In particular either or both selected wires may be removed. The proof does not give a formula for two arbitrary adjacent wires or arbitrary weights.

\section{Formal verification and scope}\label{verification}
The companion archive contains the Lean sources and all numerical witnesses as definitions with proofs. The following is the statement in \file{S753/Solution.lean}, with line breaks adjusted.
\begin{quote}\small\ttfamily
theorem solution (k : Type u) [Field k] :\\
\hspace*{1em}graphCode G.edgeFinset = \textquotedbl FQinw\textquotedbl.toList.map Char.toNat \(\land\)\\
\hspace*{1em}tau k G = 169/20 \(\land\)\\
\hspace*{1em}\(\forall\) n : \(\mathbb N\), 2 \(\le\) n \(\to\)\\
\hspace*{2em}(graphTensor k G n).asymptoticRank = (n:\(\RR\))\string^((169:\(\RR\))/20)
\end{quote}
The separate theorem \file{S753.shape} specifies adjacency. Checking the index in a particular JSON census file is an external identification step. The formal theorem uses the actual edge set. The file \file{S753.lean} also contains \file{external\_inputs}, \file{metric\_bound} and \file{rank\_limit}. In particular the assumptions in intermediate reduction lemmas are discharged. The formal definitions of the spectral-space inputs are those of the pinned library revision, whose numbering differs from that of the later manuscript.

\paragraph{Provenance.}
We use Lean~4.35.0~\cite{lean} and Mathlib~\cite{mathlib}. The graph tensor definitions and substantial parts of the reduction are due to Tomar~\cite{census}. The proof imports adapted portions of the OpenAI formalizations~\cite{code} for the rectangular formula, tensor spectra and spectral spaces. The complete graph input is transferred from the Lemmata development~\cite{khor}. The archive records versions, changes, notices and third-party licenses. Geometric infrastructure from~\cite{earliercode} is reused. Neither of the two graph equalities from that work is needed for Theorem~\ref{main}.

\paragraph{Checks.}
The release was rebuilt from an empty project output directory on the development machine. All 2,510 local modules, including the vendored sources, were compiled afresh with the installed Lean toolchain and cached Mathlib dependencies. An initial memory failure was recovered by reducing concurrency and retrying the affected modules. The sources were unchanged. The axiom audit inspected 185,708 declarations, including 133,330 theorems, from 2,506 modules containing declarations. The only axiom dependencies found were \file{propext}, \file{Classical.choice} and \file{Quot.sound}. For eight targets including \file{S753.solution}, a separate run of the Lean kernel reconstructed their dependency closure in an empty environment and compared all 234,777 referenced declarations successfully. This rerun used the same kernel implementation.
The auxiliary scripts \file{scope.py}, \file{bands.py}, \file{outer.py} and \file{ledger.py} use integer or rational arithmetic independently of Lean. They check the graph and three-block enumeration, test the 17,356 local parameter slices, re-expand the two local and 52 leaf polynomials, and recompute the 4,069 residuals from the formal data. These scripts provide narrower checks. For instance, the last script takes the input rows as given. Their justification and the order in which the conditional rows may be used are proved in Lean.

\paragraph{Limitations.}
A kernel replay verifies terms for stated definitions. It does not certify that an informal interpretation or a bibliographic claim is correct. The strongest external dependencies to inspect are the graph-tensor definitions, the transfer of the rectangular formula and the spectral-space model. The geometric rules may be useful for other graphs where mass tests fail, but the witness data here are specific to \(G\). A proof avoiding the interval certificates remains desirable.

\section*{Contributions, use of AI and availability}
Klim Rumiantsev selected and directed the project, coordinated the successive proof strategies and requested critical checks, formalization and verification. OpenAI Codex was used extensively to develop the argument, search for certificates, write the Lean proofs and checking programs, run the computations, examine prior work and draft the manuscript. This statement does not assert independent human verification of every step. The companion material~\cite{artifact} is available for inspection and reproduction. The original software is distributed under Apache-2.0, with third-party notices and terms retained. This manuscript is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\appendix
\section{The initial estimate}\label{earlyapp}
We give the scalar reduction behind~\eqref{early} to specify what the extra cells certify. In this appendix let \(W=W_r\), \(s=v-r\), \(d_c=T^2\) and \(\tau_0=m\delta\). Write \(G(W,s)=(2W-1+s^2)/(2s)\). A cell bounds
\begin{gather*}
 0<R_0\le W\le U\le\tfrac12,\qquad
 \tfrac12<s_l\le s\le s_h\le1,\qquad 0\le\alpha\le a,\\
 0\le\tau_0\le T_*,\qquad 0\le\sigma\le\min(z\tau_0,R_0^2/4),\qquad W^2+2\sigma\le1/4 .
\end{gather*}
Choose \(j>a^2\) with
\[
 (j-a^2)(w^2-j)-jG(w,s_h)^2\ge0 \qquad(w=R_0,U).
\]
The left side is concave in \(w\). If \(g\ge G(W,s)\) then~\eqref{early} is immediate. Otherwise \(g\ge t>0\), \(G(W,s)\le G(W,s_h)\) and these checks imply~\eqref{speed}. Indeed \(|\sigma-g\alpha|\le\alpha g\) and
\((j-\alpha^2)(W^2-j)>jg^2\). The latter gives both the determinant condition and \(W^2>(g+\alpha)^2\) by completing a square. Thus \(j\le d_c\le W^2\) and~\eqref{det} holds.

\paragraph{An ellipse bound.}
The minimizer may be taken in the closed convex region by metric projection. The common label at this point, the two endpoints and \(H\) has price at most one. Set
\[
 M=\tfrac12(\sqrt{W^2+2\sigma}+\sqrt{W^2-2\sigma}).
\]
The pole comparison of~\cite{earliercode}, used in \file{G7.Hull} and \file{S753.Pole}, gives, for every \(\beta>0\),
\begin{equation}\label{ellipse}
 s^2(\beta+d_c)\le ((1-M)^2+\beta)(\beta+W^2+\sigma^2/\beta).
\end{equation}
Here is the algebra of that comparison. For a radial length \(s'<s\) exceeding both endpoint lengths the planar data consist of endpoints \((d\pm T,Y)\) with \(dT=\sigma\), \(W^2=T^2+d^2+Y^2\), and a point \(s'(t',c')\) with \(t'^2+c'^2=1\). The half-sum of distances from this point to the ends is at most \(1-M\). This is the precise planar conclusion needed from the pole comparison. Ellipse support gives
\[
 (s'-dt'-Yc')^2+T^2c'^2\le(1-M)^2 .
\]
Add \(\beta(t'^2+c'^2)\) and use weighted Cauchy--Schwarz on the three terms of \(s'=(s'-dt'-Yc')+dt'+Yc'\) with weights \(1,\beta,\beta+T^2\). Multiply by \(\beta+T^2\) and let \(s'\uparrow s\). This proves~\eqref{ellipse}, including the endpoint case \(d(P,H)=s\).

\paragraph{Height and tilt.}
Take \(P\ge0\) such that
\[
 M_*=\tfrac12(s_l^2-R_0^2-(1-R_0)^2-P T_*^2)>0,\qquad
 \left(\frac{2}{R_0^3}+\frac{1+s_h^2/M_*}{j}\right)z^2\le P .
\]
Put \(X=(2W-1+s^2-P\tau_0^2)/2\) and \(\beta=X-W^2\ge M_*\). Since \(W^2-M^2=\sigma^2/M^2\), the estimate
\(2(W-M)\le 2\sigma^2/R_0^3\) follows using \(M^2\ge7W^2/8\) from \(\sigma\le W^2/4\).
Consequently \(2(W-M)+\sigma^2s^2/(\beta d_c)\le P\tau_0^2\). This gives
\[
 (1-M)^2+\beta\le s^2-X-\sigma^2s^2/(\beta d_c).
\]
Insert this upper bound in~\eqref{ellipse} and expand using \(X=\beta+W^2\) and \(d_c\le W^2\). The result is \(X^2\le s^2(W^2-d_c-\sigma^2/d_c)\). By~\eqref{det},
\[
 \sqrt{1-\alpha^2/d_c}\,X\le s(g-\sigma\alpha/d_c).
\]
Let \(A_*=G(U,s_h)\) and \(0<c_*\le\sqrt{1-a^2/j}\). Since \(0<X\le s A_*\), rationalizing the square root gives
\[
 X\le sg+\frac{s}{d_c}\left(\frac{A_*\alpha^2}{c_*(1+c_*)}-\sigma\alpha\right).
\]
The cell verifies that the parenthesis is at most \(Ej\tau_0^2\) for \(E\ge0\). For \(\alpha=\tau_0/y\) this reduces to bounding the convex quadratic
\((A_*/(c_*(1+c_*))+r)z'^2-z'\) at the endpoints of the interval for \(z'=1/y\), using the upper endpoint for \(r\). No division by \(\tau_0\) is necessary. Substitution gives~\eqref{early}.

\end{document}